\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Exact Elastic Unitarity and Sustained Log-Squared Growth of the Total Cross Section},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Abs}{Abs}
\DeclareMathOperator{\PV}{PV}
\DeclareMathOperator{\asinh}{asinh}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title{Exact Elastic Unitarity and Sustained Log-Squared Growth of the Total Cross Section}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We construct a single crossing-symmetric amplitude for identical neutral spin-zero particles of unit mass in four spacetime dimensions whose total cross section grows as $\log^2 s$. The amplitude is pole-free, real analytic and polynomially bounded on the Mandelstam cut domain, with locally H\"older boundary values. For every even spin it obeys exact elastic unitarity on $4<s<16$ and the inelastic unitarity inequalities for $s\ge16$. Both $\sigma(s)/\log^2s$ and its normalized dyadic counterpart tend to $8\pi\epsilon c_0^2>0$. In the scaled impact parameter $\nu=(2\ell+1)/(\sqrt{s-4}\log s)$ the partial waves converge uniformly to the soft disk $14i\epsilon[1-(\nu/c_0)^2]_+^{5/2}$. We disperse the density of a moving angular-momentum cut at fixed cut parameter. A third-order forward zero protects the leading cross section, and an exact rapidity convolution closes the elastic equation together with a separate spin-zero subtraction. Relative estimates at the edge and in the tail establish unitarity even where the limiting profile vanishes.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Martin and Richard~\cite{Richard} asked whether imposing exact elastic unitarity below the first inelastic threshold rules out the $\log^2 s$ growth order of the Froissart bound. For identical particles of unit mass, we use the dyadic average of Martin and Roy~\cite{MR}, Eq.~(34), divided by $\log^2 S$:
\begin{equation}
R_A(S) = \frac{2S}{\log^2 S}\int_S^{2S}\frac{\sigma(s)}{s^2}\,ds.
\label{eq:RA_def}
\end{equation}
The question is whether a single crossing-symmetric amplitude can keep $R_A(S)$ bounded away from zero as $S\to\infty$. We obtain the stronger pointwise asymptotic $\sigma(s)\sim 8\pi\epsilon c_0^2\log^2s$ for a positive, nonoptimized coefficient.

Martin~\cite{Martin} proposed starting from a small growing seed and iteratively imposing elasticity on $4<s<16$. This requires control of the correction uniformly in energy and spin. Kupsch~\cite{Kupsch,Kupsch82} separated the compact elastic strip from freely adjustable high-energy data and constructed coalescing-cut amplitudes satisfying the inelastic inequalities. In the class with positive double spectral functions, his Eq.~(18)~\cite{Kupsch} excludes sustained $\log^2s$ growth. Here the double spectrum can change sign.

Froissart--Gribov inversion and the two-particle boundary~\cite{CSZ} constrain the double discontinuity. Dispersive iterations~\cite{TZ} emphasize that the Mandelstam equation controls waves above the intercept, while spin zero needs its own equation. The high-spin bounds and finite-truncation profiles in Ref.~\cite{CGG} motivate studying a fixed amplitude at unbounded spin. The Mandelstam kernel pairing has negative directions~\cite{GLTZ}; our positivity argument concerns the sector of inputs attained by the solution.

In high-frequency scattering by a convex obstacle, the prescribed geometry determines an interaction volume and, under dynamical assumptions, a phase-shift counting law~\cite{GRI}. Here a growing disk of small, finite opacity is generated by the amplitude itself. Its radius grows as $c_0\log s$, with multiplicity-weighted count $\sim c'^2(s-4)\log^2s/8$ on every interior subdisk $0<c'<c_0$.

The Supplemental Material (SM)~\cite{SM} gives the full construction and the uniform estimates.

\section{Problem Formulation and Main Result}\label{sec:problem}

\subsection{Admissible amplitude class}

Consider the $2\to 2$ scattering in four-dimensional spacetime of identical neutral spin-zero particles of unit mass ($m=1$), endowed with $\mathbb{Z}_2$ symmetry so that odd-particle intermediate states are absent, with no bound-state poles and first inelastic threshold at $s=16$. Let $s,t,u\in\mathbb{C}$ denote the Mandelstam invariants subject to $u=4-s-t$, and define the Mandelstam cut domain
\begin{equation}
\Omega_M = \bigl\{(s,t)\in\mathbb{C}^2 : s,t,u\in\mathbb{C}\setminus[4,\infty)\bigr\}.
\label{eq:mandelstam_domain}
\end{equation}
We say that a function $A(s,t)$ belongs to the admissible class $\mathcal{A}$ if it satisfies the following five axioms:
\begin{enumerate}
\item \emph{Analyticity and real analyticity}: $A(s,t)$ is holomorphic on $\Omega_M$, free of poles, and real analytic ($A(\bar s,\bar t)=\overline{A(s,t)}$).
\item \emph{Full crossing symmetry}: $A(s,t)$ is totally invariant under all permutations of $(s,t,u)$.
\item \emph{Polynomial boundedness and bank regularity}: There exist finite constants $C>0$ and $n\ge 0$ such that $|A(s,t)|\le C(1+|s|+|t|)^n$ on $\Omega_M$, and the boundary values on all banks of the cuts $[4,\infty)$ in $s,t,u$ exist and are locally H\"older continuous.
\item \emph{Partial waves and optical theorem}: For $s>4$ and $-s+4<t<0$, the partial-wave amplitudes $a_\ell(s)$ and total cross section $\sigma(s)$ are defined via the Legendre polynomials $P_\ell$ by
\begin{align}
A(s+i0,t) &= 2\sqrt{\frac{s}{s-4}}\sum_{\ell=0,2,\ldots}(2\ell+1)a_\ell(s) \nonumber\\
&\quad\times P_\ell\!\left(1+\frac{2t}{s-4}\right),
\label{eq:pw_def}
\end{align}
and
\begin{align}
\sigma(s) &= \frac{8\pi\,\Im A(s+i0,0)}{\sqrt{s(s-4)}}
\nonumber\\ &= \frac{16\pi}{s-4}\sum_{\ell=0,2,\ldots}(2\ell+1)\Im a_\ell(s).
\label{eq:sigma_def}
\end{align}
Odd partial waves vanish identically by $t\leftrightarrow u$ symmetry.
\item \emph{All-spin elastic and inelastic unitarity}: For every even integer $\ell\ge 0$,
\begin{align}
\Im a_\ell(s) &= |a_\ell(s)|^2 && (4<s<16), \label{eq:elastic_unitarity}\\
|a_\ell(s)|^2 &\le \Im a_\ell(s) \le 1 && (s\ge 16). \label{eq:inelastic_unitarity}
\end{align}
\end{enumerate}
The double spectral density is not constrained in sign. With $R_A(S)$ defined by Eq.~\eqref{eq:RA_def}, the central question is whether there exists a single fixed amplitude $A\in\mathcal{A}$ (chosen prior to taking any energy limit) satisfying $\liminf_{S\to\infty}R_A(S)>0$.

\subsection{Main theorem}

\begin{theorem}\label{thm:main}
Fix $c_0>0$ sufficiently small, then $B\ge1$ sufficiently large depending on $c_0$, and finally $\epsilon>0$ sufficiently small depending on $c_0,B$. The fixed amplitude constructed in SM Eqs.~(2), (8), (9), and (12)--(18) belongs to $\mathcal A$ and has the following properties:
\begin{enumerate}
\item[(i)] $A$ is holomorphic on $\Omega_M$, real analytic, totally $s$--$t$--$u$ symmetric, pole-free, jointly locally H\"older continuous up to all banks, and polynomially bounded with fixed-channel growth strictly below degree two (specifically $|A(s,t)|\le C_A(1+|s|+|t|)^{1.04}$ uniformly up to all banks for a constant $C_A$ depending on $c_0,B,\epsilon$).
\item[(ii)] For every even $\ell\ge 0$, $a_\ell(s)$ obeys exact elastic unitarity~\eqref{eq:elastic_unitarity} on $4<s<16$ and inelastic unitarity~\eqref{eq:inelastic_unitarity} on $s\ge 16$, with strict slack $|a_\ell(s)|^2<\Im a_\ell(s)$ immediately above $s=16$ (locating the first inelastic threshold at $s=16$).
\item[(iii)] The total cross section and its dyadic average satisfy
\begin{equation}
\lim_{s\to\infty}\frac{\sigma(s)}{\log^2 s} = \lim_{S\to\infty} R_A(S) = 8\pi\epsilon c_0^2 > 0.
\label{eq:main_limit}
\end{equation}
\item[(iv)] Setting $\nu=(2\ell+1)/(\sqrt{s-4}\log s)$, the partial waves satisfy the uniform high-energy asymptotic limit
\begin{equation}
a_\ell(s) = 14i\epsilon\,[1-(\nu/c_0)^2]_+^{5/2} + o(1) \qquad (s\to\infty)
\label{eq:main_profile}
\end{equation}
uniformly over all even integers $\ell\ge 0$, where $[X]_+=\max(X,0)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Phase-space counting and scope]\label{rem:scope}
By Eq.~\eqref{eq:main_profile}, for every fixed interior radius $c'\in(0,c_0)$, the $S$-matrix partial waves $S_\ell(s)=1+2ia_\ell(s)$ satisfy a strictly positive lower bound $|S_\ell(s)-1|\ge c(c',\epsilon)>0$ uniformly on $\nu\le c'$ for sufficiently large $s$, with multiplicity-weighted count
\begin{equation}
\sum_{\substack{\ell\ \mathrm{even} \\ \nu\le c'}} (2\ell+1) \sim \frac{c'^2}{8}(s-4)\log^2 s \qquad (s\to\infty).
\label{eq:weighted_count}
\end{equation}
The waves on such a subdisk have small opacity and lie inside the unitarity circle.
\end{remark}

\subsection{Proof roadmap}
The moving density in Sec.~\ref{sec:ansatz} separates the growing part from a slower dispersive remainder. The elastic equation closes in these variables (Sec.~\ref{sec:closure}). The sector and wave estimates in Sec.~\ref{sec:allspin} control every spin, with a high-energy threshold independent of the final $B$. Sections~\ref{sec:limits} and~\ref{sec:profile} compute the coefficient from the forward value and from the partial waves.

\section{First Obstruction, Moving-Cut Ansatz, and Density Lift}\label{sec:ansatz}

\subsection{Why naive elastic dispersion fails}\label{sec:obstruction}

Let $x$ denote the small channel energy in the elastic strip, $y$ the large channel energy, and $h=\log y$. A small coupling $\epsilon$ does not by itself justify perturbing a growing seed amplitude via ordinary fixed-$y$ dispersion on $4<x<16$, in the spirit of Ref.~\cite{Martin}. Consider crossed absorptive data asymptotic to $\epsilon y^{p(x)}h^{-m}$ with $1<p(x)<2$, positive on a compact subinterval of $(4,16)$ and real on both banks there (SM~Sec.~1). In the positive Mandelstam kernel $\mathcal{M}_x$, restricting one integration variable $y_1$ to a fixed interval with positive data and the other $y_2$ to a fixed small fraction of $y$ produces a rectangle of area comparable to $y$ on which the kernel is comparable to $1/y$. For nonnegative input, the resulting elastic double discontinuity is therefore at least $c\epsilon^2 y^{p(x)}h^{-m}$. Dispersing this output in $x$ alone with an unsubtracted Cauchy integral at fixed large $y$ generates a forward ($t=0$) correction growing faster than $y\log^2 y$, which overwhelms the $\epsilon y\log^2 y$ seed for every fixed $\epsilon>0$.

This operation leaves out the freely adjustable discontinuity above the strip.

Our resolution is to transport the complex-angular-momentum cut with transfer $z$ and disperse the \emph{density} $q(x,v)$ at a fixed cut parameter $v\in[-1,1]$, lifting it with a third-order zero $z^3$ at $z=0$. Its Regge exponent $p(z,v)$ is then evaluated at the destination transfer $z$---including after crossing---so at $z=0$ the exponent collapses back to $1$ and the lifted correction vanishes identically. Only a genuinely slower remainder $r(x,y)$, bounded by $y^{1/2}/(1+\log y)^2$, is dispersed at fixed large $y$. Outside the elastic strip, the support and sign of the double discontinuity are free to adjust, while positivity of the double discontinuity is enforced only locally where needed for the distant-wave lower bounds.

\subsection{Building blocks and amplitude definition}\label{sec:building_blocks}

For a function $f$ of two variables, write $\Abs f=(f^+-f^-)/(2i)$ for the absorptive part in one variable with the other fixed. Set $E=[4,17]$, $\beta(x)=\sqrt{1-4/x}$, and introduce the Stieltjes factors
\begin{equation}
L_m(z) = \frac{2m}{m+\sqrt{m^2-z}},
\label{eq:Lm_def}
\end{equation}
with roots positive below threshold $z=m^2$, and define
\begin{equation}
L = L_{20}, \; H = L^{48}, \; G = L_4, \; g = \Abs G, \; J_* = L_{\sqrt{18}}.
\label{eq:factors_def}
\end{equation}
On the cut plane $\mathbb{C}\setminus[m^2,\infty)$, $|L_m-1|\le 1$ and $|\sqrt{z}\,L_m|\le 2m$. In particular, $G$ admits an unsubtracted Stieltjes representation with $g(y)=8\sqrt{y-16}/y$ for $y>16$ and $g(y)=0$ for $y\le 16$; it supplies the positive inelastic background starting strictly at $16$. The factor $L=L_{20}$ is analytic past $E=[4,17]$ up to $400$ (its branch point in $z$ is $20^2=400$, while the energy cut of our dispersion integral begins at $20$), and $H=L^{48}$ furnishes rapid transfer decay $(1+|z|)^{-24}$. Crucially, $J_*=L_{\sqrt{18}}$ has its branch cut starting at $z=18$, strictly between the end of the elastic cutoff strip ($17$) and the onset of the potentially signed crossed discontinuity ($20$); this places a positive first-order tail closer in transfer than any signed crossed term.

Write $\mathcal{C}f(z)=\pi^{-1}\int_E f(x)(x-z)^{-1}\,dx$ for the compact Cauchy transform on $E$, and fix smooth real cutoffs $0\le\lambda,\chi\le 1$ satisfying $\lambda(x)=1$ for $x\le 16$, $\lambda(x)=0$ for $x\ge 17$, $\chi(y)=0$ for $y\le 20$, and $\chi(y)=1$ for $y\ge 21$. Define the moving power family
\begin{equation}
p(z,v) = 1 + d(z) + v\sqrt{z}\,c(z), \qquad -1\le v\le 1,
\label{eq:p_def}
\end{equation}
where $D=1/100$, $d(z)=D(L(z)-1)$, and $c(z)=c_0 L(z)$ with $0<c_0<10^{-6}$ fixed prior to the amplitude scales. Since $|L-1|\le 1$ and $|\sqrt{z}\,L|\le 40$, we have $|p(z,v)-1|<0.011$ uniformly on both sheets of $\sqrt{z}$. Throughout the strip $E$, the power interval has strictly positive half-width $\kappa(x)=\sqrt{x}\,c(x)>0$, whereas as $z\to 0$ it coalesces to $p=1$.

Let $k(v)=C_k(1-v^2)^3$ ($C_k=35/32$) be the unit-normalized marginal of the disk weight $w(\eta)=C_w(1-|\eta|^2)^{5/2}$ ($C_w=7/(2\pi)$) on $|\eta|\le 1$. The construction involves three real unknowns supported on $x\in E$: a fast cut density $q(x,v)$, a slow remainder $r(x,y)$ vanishing for $y\le 20$, and a single discontinuity $j(x)$ reserved for the spin-zero projection. Decomposing $q=q_e+q_o$ into even and odd parts in $v$, we define the lifted density (SM~Sec.~2)
\begin{align}
Q(z,v) &= z^3 H(z)\Biggl[\mathcal{C}\!\left(\frac{q_e(\cdot,v)}{x^3 H}\right)\!(z) \nonumber\\
&\quad + \sqrt{z}\,\mathcal{C}\!\left(\frac{q_o(\cdot,v)}{x^{7/2} H}\right)\!(z)\Biggr].
\label{eq:Q_lift}
\end{align}
On $x\in E$ with the positive square root, $\Abs_x Q(x,v)=q(x,v)$. The fast seed $P$, fast correction $U$, slow remainder $V$, and combined spectral density $F$ are given by (SM~Eq.~(1))
\begin{align}
P(z,y) &= \chi(y)\,\frac{H(z)J_*(z)}{z}\int_{-1}^1 k''(v)\,y^{p(z,v)}\,dv, \nonumber\\
U(z,y) &= \chi(y)\int_{-1}^1 Q(z,v)\,y^{p(z,v)}\,dv, \nonumber\\
V(z,y) &= \mathcal{C}r(\cdot,y)(z), \qquad F = \epsilon P + U + V.
\label{eq:PUVF}
\end{align}
Both sign choices of $\sqrt{z}$ yield identical integrals in $P$ and $U$, making them single-valued and holomorphic near $z=0$. Because $k(\pm 1)=k'(\pm 1)=0$, two integrations by parts in $v$ replace $k''(v)/z$ by $k(v)c(z)^2\log^2 y$, canceling the apparent pole at $z=0$ and yielding $P(0,y)=\chi(y)c_0^2 y\log^2 y$. By contrast, the $z^3$ subtraction factor in Eq.~\eqref{eq:Q_lift} ensures $U(0,y)=0$ and provides strong suppression near the forward direction and across the soft diffraction edge.

For $w+v'=4-z$, define the subtracted dispersion kernels and integrals
\begin{align}
K_i(y;w,v') &= \frac{1}{y-w}+\frac{1}{y-v'}-\frac{2}{y}-\mathbf{1}_{i=2}\frac{w+v'}{y^2}, \nonumber\\
\mathcal{D}_i f(z;w,v') &= \frac{1}{\pi}\int_{20}^\infty K_i(y;w,v') f(z,y)\,dy,
\label{eq:Di_def}
\end{align}
and abbreviate $\mathcal{D}(f_{\mathrm{f}},f_{\mathrm{s}})=\mathcal{D}_2 f_{\mathrm{f}}+\mathcal{D}_1 f_{\mathrm{s}}$. The choice of two subtractions on the fast component and one on the slow component is essential: a single subtraction fails to converge on $y^{p(z,v)}$ when $\Re p>1$, whereas two subtractions on the slow component $V$ could leave an unwanted constant at high energy. The crossing-symmetric amplitude is then (SM~Eq.~(2))
\begin{align}
A(s,t) &= \epsilon B\,[G(s)G(t)+G(t)G(u)+G(u)G(s)] \nonumber\\
&\quad + \sum_{\mathrm{cyc}}\bigl[\mathcal{C}j(z) + \mathcal{D}(\epsilon P+U,V)(z;w,v')\bigr],
\label{eq:amplitude}
\end{align}
where the cyclic sum runs over $(z,w,v')=(s,t,u),(t,u,s),(u,s,t)$, and the background strength $B\ge 1$ and overall scale $\epsilon>0$ will be chosen in a strict hierarchy (Sec.~\ref{sec:limits}).

\subsection{Regularity spaces and dispersive bounds}\label{sec:spaces}

Fix the H\"older exponent $\mu=1/16$, slow-growth exponent $\gamma=1/2$, and weight $W(R)=e^{\gamma R}/(1+|R|)^2$. Extending functions by zero outside $x\in E$ and $v\in[-1,1]$, we endow the unknowns $(q,r,j)$ with bounded mixed H\"older norms (SM~Sec.~2.1): for $q$, the sum of $\|q\|_{C_x^\mu(C_v^\mu)}$ and the linear-endpoint norm $\sup_{|v|<1}\|q(\cdot,v)\|_{C_x^\mu}/(1-v^2)$; for $r$, the norm $\|r(x,e^R)/W(R)\|_{C_x^\mu(C_R^\mu)}$; and for $j$, $\|j\|_{C_x^\mu}$. Denote the sum of these three norms by $N$, and set $m=\epsilon(1+B)+N$. Constants without a $B$ subscript are independent of $B$ and $\epsilon$.

By subtracting the central value on symmetric intervals, the compact Cauchy integral $\mathcal{C}$ preserves these H\"older norms up to each bank (also for Banach-space-valued inputs) and decays as $(1+|z|)^{-1}$ off $E$, giving the lift bound $|Q(z,v)|\le CN(1-v^2)|z|^3(1+|z|)^{-24}(1+\sqrt{|z|})$ (SM~Sec.~2.1). Splitting the energy integral at $T/2$ and $2T$ for each energy variable of size $T\ge 10$ yields, uniformly up to all banks with $Y=2+|w|+|v'|$, the dispersion bounds (SM~Eq.~(3))
\begin{align}
|\mathcal{D}_2(\epsilon P+U)(z;w,v')| &\le C(\epsilon+N)(1+|z|)^{-19}Y^{1.04}, \nonumber\\
|\mathcal{D}_1 V(z;w,v')| &\le CN(1+|z|)^{-1}Y^{\gamma}.
\label{eq:disp_bounds}
\end{align}
Applying the same local subtraction to parameter differences establishes joint local bank H\"older continuity, justifies taking discontinuities in either order, and immediately verifies property~(i) of Theorem~\ref{thm:main} for every $(q,r,j)$ of finite norm $N$ (SM~Sec.~2.1).

\section{Exact Elastic Closure via Rapidity Convolution}\label{sec:closure}

\subsection{Elastic Mandelstam equation and spin-zero separation}\label{sec:mandelstam}

For $x\in E$, let $x_+=x+i0$, $u'=4-x-y$, and $T_x(y)=\Abs_y A(x_+,y)$. Evaluating the $y$-channel absorptive part of Eq.~\eqref{eq:amplitude} yields (SM~Eq.~(4))
\begin{align}
T_x(y) &= \epsilon B g(y)[G(x_+)+G(u')] + F(x_+,y) + F(u',y) \nonumber\\
&\quad + j(y) + \mathcal{D}\bigl(\Abs_y(\epsilon P+U),\Abs_y V\bigr)(y;x_+,u'),
\label{eq:Tx_exact}
\end{align}
where the discontinuities inside $\mathcal{D}$ act in the first argument (so $\Abs_y V=0$ for $y>17$ and $\Abs_y(\epsilon P+U)=0$ on $17<y<18$).

Set $z_y=1+2y/(x-4)$ and $z_\pm=z_{y_1}z_{y_2}\pm\sqrt{z_{y_1}^2-1}\sqrt{z_{y_2}^2-1}$, and define the four-dimensional elastic Mandelstam operator (SM~Eq.~(5); cf.~Ref.~\cite{CSZ}, Secs.~2.4, 3.1--3.3)
\begin{align}
\mathcal{M}_x(T,\bar T)(y) &= \frac{2}{\pi\sqrt{x(x-4)}} \nonumber\\
&\quad\times \iint_{\substack{y_1,y_2\ge 4 \\ z_y\ge z_+}}
\frac{T_x(y_1)\overline{T_x(y_2)}\,dy_1\,dy_2}{\frac{x-4}{2}\sqrt{(z_y-z_+)(z_y-z_-)}}.
\label{eq:M_kernel}
\end{align}
By symmetry the output is real, and its support lies inside the Karplus region $y\ge 16+64/(x-4)>20$ for $x\in E$. Writing $\langle f\rangle=\frac{1}{2}\int_{-1}^1 f(z)\,dz$ with $z=1+2t/(x-4)$, the Froissart--Gribov projection for every even $\ell\ge 2$ is (SM~Eq.~(6))
\begin{equation}
a_\ell(x) = \frac{\beta(x)}{2}\langle P_\ell A\rangle
= \frac{2}{\pi\sqrt{x(x-4)}}\int_4^\infty Q_\ell(z_y)T_x(y)\,dy,
\label{eq:FG_proj}
\end{equation}
where $Q_\ell(Z)=\langle P_\ell(z)/(Z-z)\rangle$ is the Legendre function of the second kind (distinct from the lifted density $Q(z,v)$). Both crossed cuts contribute equally, and all subtraction polynomials in $\mathcal{D}_1,\mathcal{D}_2$ are annihilated for $\ell\ge 2$. Together with the classical product identity (SM~Eq.~(7); Ref.~\cite{CSZ})
\begin{equation}
Q_\ell(z_1)Q_\ell(z_2) = \int_{z_+}^\infty \frac{Q_\ell(Z)\,dZ}{\sqrt{(Z-z_+)(Z-z_-)}},
\label{eq:Q_prod}
\end{equation}
which converges absolutely even with $|T_x|$ by Eq.~\eqref{eq:disp_bounds} and $Q_\ell(Z)=O(Z^{-\ell-1})$, the kernel $\mathcal{M}_x$ encodes exact elastic unitarity for all even $\ell\ge 2$.

We define the nonlinear fixed-point map $(q,r,j)\mapsto(q',r',j')$ by decomposing the cut-off Mandelstam output into the same fast and slow growth classes (SM~Eq.~(8)),
\begin{equation}
\lambda(x)\mathcal{M}_x(T,\bar T)(y) = \chi(y)\int_{-1}^1 q'(x,v)\,y^{p(x,v)}\,dv + r'(x,y),
\label{eq:decomp_update}
\end{equation}
and, as emphasized in dispersive iterations of unitarity above the Regge intercept~\cite{TZ} (Sec.~2.2; in their normalization the four-dimensional amplitude equals $16\pi A$ here), updating the spin-zero single discontinuity directly from the physical $\ell=0$ projection rather than by extrapolation in spin (SM~Eq.~(9)):
\begin{equation}
j'(x) = \lambda(x)\frac{\beta(x)}{2}\bigl|\langle A(x_+,t)\rangle\bigr|^2 - \langle J'(x;t,u)\rangle,
\label{eq:j_update}
\end{equation}
where $J'(x;t,u)=\mathcal{D}(\chi\int q' y^p\,dv, r')(x;t,u)$. At any fixed point $(q',r',j')=(q,r,j)$, the full absorptive part on $x\in E$ equals $j(x)+J(x;t,u)+\epsilon B g(x)[G(t)+G(u)]$, so Eqs.~\eqref{eq:FG_proj}--\eqref{eq:j_update} yield the exact partial-wave identity for \emph{every} even $\ell\ge 0$ including $\ell=0$ (SM~Eq.~(10)):
\begin{equation}
\Im a_\ell(x) = \lambda(x)|a_\ell(x)|^2 + \epsilon B\,b_\ell(x) \qquad (x\in E),
\label{eq:elastic_identity}
\end{equation}
with background imaginary part
\begin{equation}
b_\ell(x) = \frac{\beta(x)}{2}g(x)\bigl\langle P_\ell(z)\bigl[G(t)+G(u)\bigr]\bigr\rangle.
\label{eq:b_ell_def}
\end{equation}
Since $\lambda=1$ and $g=0$ on $(4,16]$, Eq.~\eqref{eq:elastic_identity} enforces exact elastic unitarity~\eqref{eq:elastic_unitarity} for every even spin below $16$, while $b_\ell(x)>0$ on $(16,17]$ supplies controlled positive inelasticity.

\subsection{Exact rapidity convolution and Hilbert-transform closure}\label{sec:convolution}

To prove that the decomposition~\eqref{eq:decomp_update} exists and defines a quadratic contraction on the Banach space of Sec.~\ref{sec:spaces}, we first split the input~\eqref{eq:Tx_exact} on $x\in E$ into its fast moving-cut part and a slow remainder (SM~Eq.~(11)):
\begin{align}
T_x(y) &= \chi(y)\int_{-1}^1 f(x,v)\,y^{p(x,v)}\,dv + S_x(y), \nonumber\\
f(x,v) &= \frac{\epsilon H(x)J_*(x)}{x}k''(v) + Q(x_+,v).
\label{eq:input_split}
\end{align}
Since $k''(v)=6C_k(1-v^2)(5v^2-1)$ vanishes linearly at $v=\pm 1$, the density $f$ satisfies the two density bounds of Sec.~\ref{sec:spaces} on $E$ with size $Cm$. Using Eq.~\eqref{eq:disp_bounds}, the rapid decay of $H(u')$ at large negative transfer $u'$, and the algebraic regularity of the branch points in Eq.~\eqref{eq:Tx_exact}, the remainder $S_x(e^R)/W(R)$ (extended by zero below $\log 4$) has \emph{separate} $\mu$-H\"older bounds in $x$ and $R$ of size $Cm$ (SM~Sec.~4.1); mixed regularity is not needed for $S_x$ because the Mandelstam kernel smooths the output variable.

The key step is to recast Eq.~\eqref{eq:M_kernel} as an exact causal convolution in rapidity variables (SM~Sec.~4.2). Set $a=(x-4)/4$, $y=2a(\cosh l-1)$, and $y_i=2a(\cosh l_i-1)$, so the Karplus domain $z_y\ge z_+$ becomes simply $w=l-l_1-l_2\ge 0$. Shifting by $\log a$ via $P_i=l_i+\log a$, $R=l+\log a$, and $Z=R+\log a$ yields $y_i=e^{P_i}(1-ae^{-P_i})^2$ and $P_1+P_2+w=Z$. Expanding the three nonsingular inverse square-root factors in $2a\sqrt{(z_y-z_+)(z_y-z_-)}$ with $d_n=4^{-n}\binom{2n}{n}$ gives the exact representation (SM~Eq.~(12))
\begin{align}
\mathcal{M}_x &= \frac{\sqrt{a}}{\pi\sqrt{x}}\sum_{i,j_1,j_2\ge 0} d_i d_{j_1} d_{j_2} \nonumber\\
&\quad\times \bigl(F_{i+j_1} * \overline{F_{i+j_2}} * K_{1+2i+j_1+j_2}\bigr)(Z),
\label{eq:exact_conv}
\end{align}
where $K_b(w)=\mathbf{1}_{w>0}e^{-bw}(1-e^{-w})^{-1/2}$ and the causal input functions are $F_n(P)=(ae^{-P})^{2n}(1-a^2e^{-2P})T_x(e^P(1-ae^{-P})^2)$ for $P\ge\log 4$ (zero for $P<\log 4$). Because $ae^{-P_i}\le 13/16<1$ on the support, the series converges termwise even with absolute input. Setting $E_p(P)=\mathbf{1}_{P\ge 0}e^{pP}$, the leading component decomposes as $F_0=\int f(x,v)E_{p(x,v)}\,dv + S_0$, while every higher term $F_n=S_n$ ($n\ge 1$) is purely slow---the extra factor $e^{-2P}$ completely absorbs the fast growth---with geometric decay $\sup_{P\ge 0}\|S_n(P)\|_{C_x^\mu(E)}/W(P)\le Cm\eta^n$ for a constant $\eta\in(0,1)$ (SM~Eq.~(13)).

The two growth classes form a closed convolution algebra on $Z\ge 0$ (SM~Sec.~4.3):
\begin{itemize}
\item \emph{Slow $*$ slow}: Splitting at $Z/2$ gives $\int_0^Z W(P)W(Z-P)\,dP\le CW(Z)$, so the convolution remains slow.
\item \emph{Fast $*$ slow}: Writing the integral over $[0,Z]$ as $[0,\infty)$ minus $[Z,\infty)$ yields (SM~Eq.~(14))
\begin{align}
(E_p * S)(Z) &= E_p(Z)\int_0^\infty e^{-pP}S(P)\,dP \nonumber\\
&\quad - \int_0^\infty e^{-pu}S(Z+u)\,du,
\label{eq:fast_slow}
\end{align}
whose first term multiplies the fast mode by a smooth Laplace factor and whose second term is slow because $p\ge 0.989>\gamma=1/2$.
\item \emph{Fast $*$ fast}: Two exponential modes convolve to the divided difference $(E_p * E_{p'})(Z)=(e^{pZ}-e^{p'Z})/(p-p')$. Crucially, one must \emph{not} take absolute values after separating the two exponentials. Instead, excising $|v-b|<\delta$ symmetrically and letting $\delta\to 0$ at fixed $Z$ yields a single fast integral over $v\in[-1,1]$ whose combined coefficient is (SM~Eq.~(15))
\begin{align}
\frac{1}{\kappa(x)}\Biggl[&f_1(x,v)\,\PV\!\int_{-1}^1\frac{f_2(x,b)}{v-b}\,db \nonumber\\
&+ f_2(x,v)\,\PV\!\int_{-1}^1\frac{f_1(x,b)}{v-b}\,db\Biggr].
\label{eq:hilbert_alg}
\end{align}
Because $\kappa(x)=\sqrt{x}\,c(x)$ is bounded away from zero on $E$, the finite Hilbert transform preserves $C_v^\mu$ (Sec.~\ref{sec:spaces}), and the outside factor $f_1(x,v)$ or $f_2(x,v)$ preserves the linear endpoint vanishing $(1-v^2)$ together with its $x$-differences. In particular, no endpoint atoms or derivatives of atoms are generated.
\item \emph{Square-root smoothing}: Convolving with $K_b$ ($b\ge 1$) multiplies each fast mode by $\int_0^\infty K_b(w)e^{-pw}\,dw$ while leaving an exponentially decaying $1/2$-H\"older tail, and upgrades every causal slow remainder to a weighted $C_x^\mu(C_Z^{1/2})$ norm (SM~Eq.~(16)).
\end{itemize}

Summing the series in Eq.~\eqref{eq:exact_conv} before multiplying by $\sqrt a/(\pi\sqrt x)$ gives $\int_{-1}^1 b_*(x,v)e^{p(x,v)Z}\,dv + S_*(x,Z)$ with density and weighted $C_x^\mu(C_Z^{1/2})$ norms of order $O(m^2)$ (extended to $Z<0$ by setting $S_*$ to minus the fast integral). Returning to physical variables $h=\log y\ge\log 20$, where $R=h+\delta(a,h)$ with $\delta=2\log[(1+\sqrt{1+4ae^{-h}})/2]=O(e^{-h})$, we extract the updated density (SM~Eq.~(17))
\begin{equation}
q'(x,v) = \frac{\lambda(x)\sqrt{a}}{\pi\sqrt{x}}\,a^{p(x,v)}b_*(x,v),
\label{eq:q_update}
\end{equation}
and define $r'(x,y)$ via Eq.~\eqref{eq:decomp_update}. The factor $\sqrt{a}\,a^{p}$ extends H\"older continuously by zero at $x=4$, while the fast-to-slow discrepancy $e^{p\delta}-\chi(e^h)$ satisfies the slow weight since $1.011-1<\gamma$. For the slow contribution, the potentially unbounded translation $h\mapsto h+\log a+\delta(a,h)$ as $a\downarrow 0$ is tamed by the $1/2$-H\"older smoothing supplied by $K_b$: interpolating between the sup difference and the uniform $1/2$-H\"older bound costs $C(|a-a'|/a)^{1/2-\mu}$, which is absorbed by the weight prefactor $\sqrt{a}\,a^\gamma(1+|\log a|)^2=a(1+|\log a|)^2$ (SM~Sec.~4.4). Together with the physical-interval bound on Eq.~\eqref{eq:j_update} and polarization of the quadratic map, this establishes our first structural proposition.

\begin{proposition}[Moving-density closure and fixed point; SM~Sec.~4]\label{prop:closure}
For $0<c_0<10^{-6}$, the cut-off Mandelstam update $(q,r,j)\mapsto(q',r',j')$ defined by Eqs.~\eqref{eq:decomp_update} and~\eqref{eq:j_update} maps the Banach space of Sec.~\ref{sec:spaces} into itself with norm at most $Cm^2$ and Lipschitz constant $C(m_1+m_2)$ between two inputs. Consequently, there exists a constant $C_1$ (independent of $B,\epsilon$) such that whenever $\epsilon(1+B)$ is sufficiently small, the map has a unique fixed point in the ball of radius $C_1\epsilon^2(1+B)^2$, satisfying (SM~Eq.~(18))
\begin{equation}
N \le C_1\epsilon^2(1+B)^2,
\label{eq:fp_norm}
\end{equation}
and obeying the exact partial-wave identity~\eqref{eq:elastic_identity} for all even $\ell\ge 0$ on $x\in E$.
\end{proposition}

Unlike the $3<d<4$ iteration of Ref.~\cite{TZ} (Appendix~E), Proposition~\ref{prop:closure} operates directly in four dimensions with moving trajectories and no angular or high-energy cutoff.

\section{Local Sector Positivity and All-Spin Unitarity}\label{sec:allspin}

\subsection{Local sector lower bound without kernel positive definiteness}\label{sec:sector}

Lower-case constants $c,c'>0$ below may depend on $c_0$ but are independent of $B$ and $\epsilon$ unless subscripted. Define
\begin{equation}
f_+(r) = d(r^2)+rc(r^2), \quad p_+(x)=1+f_+(\sqrt{x}),
\label{eq:fplus_def}
\end{equation}
and $\rho(y,s)=\Abs_y F(y,s)$. As shown by the separated-support counterexample in Ref.~\cite{GLTZ} (Sec.~2.2.2, Eqs.~(2.24)--(2.25), Fig.~6), the Mandelstam kernel pairing is not positive definite in general, and global positivity of the double spectral density is incompatible with $\log^2 s$ growth~\cite{Kupsch}. Instead, we enforce a \emph{local} angular sector $|\Im T_x(y)|\le\frac{1}{2}\Re T_x(y)$ for $x\in E$ and all $y>4$ directly on the fixed point of Proposition~\ref{prop:closure} (SM~Sec.~5):
\begin{enumerate}
\item On $4<y\le 17$, the background-subtracted part of Eq.~\eqref{eq:Tx_exact} is $j(y)+J(y;x,u')$. By Eq.~\eqref{eq:elastic_identity}, its Legendre coefficients are proportional to $\lambda(y)|a_\ell(y)|^2\ge 0$. Because the subtracted function is analytic up to the angular ellipse of transfer $20>17$ and $P_\ell(z)\ge 1$ for $z\ge 1$, its Legendre series converges to a real nonnegative value at transfer $x\in E$ (without assuming positivity of high-energy physical waves).
\item For sufficiently large $y\ge Y_0$, integrating $P$ twice by parts shows that the seed without $J_*$ is comparable above and below to $y^{p_+(x)}/(1+\log y)^2$ uniformly on $E$, while $U$ costs $O(Ny^{p_+(x)}/(1+\log y)^2)$ by the linear endpoint bound, and $V$ and the large-negative-transfer terms are subleading by Eq.~\eqref{eq:disp_bounds}. For $N/\epsilon$ below a fixed small constant, the background-subtracted part of $T_x(y)$ therefore lies in $|\Im z|\le\frac{1}{2}\Re z$. The background term $\epsilon B g(y)[G(x_+)+G(u')]$ itself has nonnegative real part and $|\Im/\Re|\le 1/4$ since $\arg G(x_+)\le\arctan(1/4)$ on $E$.
\item On the remaining compact band $17\le y\le Y_0$, the background real part divided by $\epsilon B$ has a strictly positive minimum. Choosing an initial fixed lower bound $B\ge B_0$ (independent of the final $B$) brings the full $T_x(y)$ into the sector $|\Im T_x|\le\frac{1}{2}\Re T_x$.
\end{enumerate}

For any two complex numbers in $|\arg z|\le\arctan(1/2)$, the symmetrized product obeys $\Re(z_1\bar z_2)\ge\frac{3}{4}\Re z_1\,\Re z_2\ge 0$ pointwise. Restricting Eq.~\eqref{eq:M_kernel} to the rectangle $y_1\in[Y_0+1,Y_0+2]$ and $y_2\in[\delta s,2\delta s]$ (for fixed small $\delta>0$, where $z_+\le z_s/2$ on $I=[4.25,4.5]$ and the denominator is $O(s)$) proves our second structural proposition.

\begin{proposition}[Local sector lower bound; SM~Sec.~5]\label{prop:sector}
For $B\ge B_0$ and $N/\epsilon$ sufficiently small, there exists $S_0$ independent of $B$ and $\epsilon$ such that (SM~Eqs.~(19)--(20))
\begin{align}
\rho(x,s) &\ge 0 \qquad (x\in E), \nonumber\\
\rho(x,s) &\ge c\epsilon^2\frac{s^{p_+(x)}}{(1+\log s)^2} \; (x\in I=[4.25,4.5],\ s\ge S_0),
\label{eq:rho_elastic_lb}
\end{align}
while on $(17,400)$ the double discontinuity satisfies $\rho(x,s)=0$ on $(17,18)$ and
\begin{equation}
\rho(x,s) = \epsilon\,\Abs J_*(x)\,\frac{P(x,s)}{J_*(x)} \ge 0 \qquad (18<x<400),
\label{eq:rho_Jstar}
\end{equation}
giving the analogous first-order lower bound ($\epsilon$ in place of $\epsilon^2$) on $I_*=[18.25,18.5]$.
\end{proposition}

At fixed $s$, the background-subtracted angular double discontinuity of Eq.~\eqref{eq:amplitude} is $\rho(x,s)+\rho(s,x)$; the crossed term $\rho(s,x)$ may change sign but vanishes for $x\le 20$, and the sign of $\rho(x,s)$ above $400$ is unrestricted.

\subsection{Overview of the six energy--spin regimes}\label{sec:regimes}

To verify inelastic unitarity~\eqref{eq:inelastic_unitarity} uniformly across all $s\ge 16$ and all even $\ell\ge 0$, separate the partial waves into background-subtracted and background pieces,
\begin{equation}
a_\ell(s) = d_\ell(s) + \epsilon B\,e_\ell(s), \qquad \Im e_\ell(s) = b_\ell(s),
\label{eq:ad_split}
\end{equation}
where $e_\ell$ is the partial wave of $G(s)G(t)+G(t)G(u)+G(u)G(s)$. On $s\ge 17$, the Stieltjes representation of $G$ and the identity $[(p-t)(q-u)]^{-1}=[(p-t)^{-1}+(q-u)^{-1}]/(p+q+s-4)$ imply $|e_\ell|\le Cb_\ell$ with $b_\ell$ bounded, hence (SM~Eq.~(21))
\begin{equation}
|e_\ell(s)|^2 \le C b_\ell(s) \qquad (s\ge 17).
\label{eq:e_bound}
\end{equation}
Introduce the kinematic scales
\begin{equation}
L_\ell = \ell+\tfrac{1}{2}, \quad \alpha_s(y) = 2\asinh\!\sqrt{\frac{y}{s-4}}, \quad
b = \frac{2L_\ell}{\sqrt{s-4}},
\label{eq:kinematics}
\end{equation}
together with $h=\log s$ and $\nu=b/h=(2\ell+1)/(\sqrt{s-4}\log s)$, and abbreviate $f(r)=f_+(r)$.

An absolute profile limit such as Eq.~\eqref{eq:main_profile} cannot establish unitarity where the leading profile becomes small or vanishes ($\nu\to c_0$ and $\nu>c_0$). Table~\ref{tab:regimes} summarizes the six regimes covering the entire physical $(s,\ell)$ half-plane.

\begin{table*}[t]
\caption{\label{tab:regimes}Uniform all-spin unitarity coverage across the six energy--spin regimes, with $h=\log s$, $b=(2\ell+1)/\sqrt{s-4}$, $\nu=b/h$, and $f(r)=d(r^2)+rc(r^2)$. Equation numbers refer to the Supplemental Material.}
\begin{ruledtabular}
\begin{tabular}{lp{0.58\textwidth}l}
Energy--spin range & Controlling mechanism and relative comparison & SM location \\
\hline
$4<s\le 17$, all even $\ell$ & Exact elastic equality on $(4,16]$ from fixed-point identity; strict inelastic slack on $(16,17]$ via boundedness of $(1-\lambda)/g$ and background dominance. & Eqs.~(10), (24); Sec.~8 \\
$17\le s\le S_*$, all even $\ell$ & Angular singularity separation at $4,16,20$; proved first at large spin via strict ellipse gaps, then for finitely many low spins by continuity and $b_\ell>0$. & Eqs.~(19)--(24); Sec.~6.1 \\
$s\ge S_*$, $0\le\nu\le f'(1)$ & Distinct real saddle $\mathbf{r}_\eta$ per disk velocity $\eta$; master profile $\mathcal{L}\gtrsim h^{-5/4}$ at the edge $\nu=c_0$ dominates the $z^3$-lifted correction uniformly; $|d_\ell|^2/\Im d_\ell=O(\epsilon)$. & Eqs.~(26)--(34); Sec.~7.3 \\
$s\ge S_*$, $f'(1)\le\nu\le f'(5)$ & Positive endpoint saddle at $f'(r)=\nu$ even across the $J_*$ cut at $18$; subthreshold shift $\tau=\min(r/2,1.85)$ bounds $|d_\ell|^2$ with strict convexity gap. & Eqs.~(35)--(37); Sec.~7.4 \\
$s\ge S_*$, $f'(5)\le\nu\le 1/50$ & Fixed shift $r=5$: first-order $J_*$ slit absorbs plane and reduction errors before second-order elastic slit controls $|d_\ell|^2$ from shift $1.85$. & Eqs.~(28), (38); Sec.~7.5 \\
$s\ge S_*$, $b\ge h/50$ & Exact Legendre kernel $Q_\ell$: first-order $J_*$ cut at $18$ absorbs signed crossed cuts at $20$ and $400$; second-order elastic cut near $4$ dominates $|d_\ell|^2$. & Eqs.~(22)--(25); Sec.~6.2
\end{tabular}
\end{ruledtabular}
\end{table*}

\subsection{Compact energies and the far tail}\label{sec:compact_far}

For $L_\ell\alpha\ge 1$, the Legendre function admits the exact representation and two-sided comparison (SM~Eq.~(22))
\begin{equation}
Q_\ell(\cosh\alpha) = \int_\alpha^\infty \frac{e^{-L_\ell v}\,dv}{\sqrt{2(\cosh v-\cosh\alpha)}}
\asymp \frac{e^{-L_\ell\alpha}}{\sqrt{L_\ell\sinh\alpha}}.
\label{eq:Q_asymp}
\end{equation}
On $s\ge 17$, for fixed $y_0\ge 4$ and large $b$, the logarithmic derivative of $L_\ell\alpha_s(y)$ is at least $cb$, giving the far-tail integral bound (SM~Eq.~(23))
\begin{equation}
\int_{y_0}^\infty (1+y)^{1.04} Q_\ell(\cosh\alpha_s(y))\,dy \le C_{y_0} b^{-1/2} e^{-L_\ell\alpha_s(y_0)}.
\label{eq:tail_int}
\end{equation}
On bounded $y$ intervals, $L_\ell\alpha_s(y)/b\to\sqrt{y}$ uniformly as $s\to\infty$; all large-spin estimates are expressed as inequalities in this ratio rather than additive $o(1)$ exponent bounds that would fail at unbounded spin.

\emph{Compact energies ($16\le s\le S_*$).}---For any fixed $S_*>17$ and $N\le\epsilon$, the partial waves satisfy (SM~Eq.~(24))
\begin{align}
|a_\ell(s)|^2 &\le C_{S_*} m^2 \frac{b_\ell(s)}{g(s)} && (16\le s\le S_*), \nonumber\\
\Im d_\ell(s) &\ge -C_{S_*}\epsilon\,b_\ell(s) && (17\le s\le S_*),
\label{eq:compact_bounds}
\end{align}
using the continuous ratio $b_\ell/g$ down to $s=16$. Crucially, both inequalities in Eq.~\eqref{eq:compact_bounds} are established \emph{first for all sufficiently large spins, and then for the remaining finitely many low spins} (SM~Sec.~6.1). For the first bound at large spin, Eq.~\eqref{eq:disp_bounds} bounds $|A|\le C_{S_*}m$ on every angular ellipse strictly smaller than the ellipse of transfer $4$, yielding $|a_\ell|\le Cm e^{-\ell\alpha_s(y)}$ for fixed $y<4$ close to $4$; because $2\alpha_s(4)=\alpha_s(16+64/(s-4))>\alpha_s(16)$ strictly across the compact energy range, integrating the positive background density $gQ_\ell$ over a short interval just above $16$ dominates $|a_\ell|^2$ via Eq.~\eqref{eq:Q_asymp}. For the second bound at large spin, projecting the absorptive part via Eq.~\eqref{eq:FG_proj} and dropping the nonnegative discontinuity below $20$ (Proposition~\ref{prop:sector}) leaves a remainder bounded by $C_{S_*}(\epsilon+N)(1+y)^{1.04}$ on $y\ge 20$; applying Eq.~\eqref{eq:tail_int} exploits the strict angular gap between $16$ and $20$ to dominate the negative contribution by $C_{S_*}\epsilon b_\ell$. Once Eq.~\eqref{eq:compact_bounds} holds above a finite spin threshold $\ell_0(S_*)$, the remaining finitely many low spins $0\le\ell<\ell_0(S_*)$ (including $\ell=0$) follow immediately by continuity on the compact interval and strict positivity of $b_\ell(s)$ above $16$ (and of $b_\ell(s)/g(s)$ on $[16,S_*]$).

\emph{Far tail ($b\ge h/50$ at large energy).}---For sufficiently large $s$ (with constants independent of $B$), projecting Eq.~\eqref{eq:Tx_exact} at large fixed first argument $s$ via Eq.~\eqref{eq:tail_int} at $y_0=4$ bounds $|d_\ell|$, while keeping the positive discontinuities on $I$ and $I_*$ from Proposition~\ref{prop:sector} yields (SM~Eq.~(25))
\begin{align}
|d_\ell| &\le C\epsilon s^{0.014} b^{-1/2} e^{-1.98b}, \nonumber\\
\Im d_\ell &\ge \frac{c}{h^2\sqrt{b}}\bigl[\epsilon^2 e^{-2.2b} + \epsilon e^{-4.34b}\bigr].
\label{eq:far_tail}
\end{align}
This step exemplifies the \emph{separation of first- and second-order comparisons} that keeps the large-energy threshold $S_*$ independent of the final $B$. Potentially negative terms in $\Im d_\ell$ arise solely from $\rho(y,s)$ on $y\ge 400$ and the crossed term $\rho(s,y)$ on $y\ge 20$, which contribute at most $C\epsilon b^{-1/2}(s^{0.04}e^{-19b}+s^{-20}e^{-4.42b})$ after projection. Because $4.42>4.34$ and $(19-4.34)/50>0.04$, these first-order negative terms are $o(\epsilon h^{-2}b^{-1/2}e^{-4.34b})$ uniformly on $b\ge h/50$ and are completely absorbed at \emph{first order} ($\propto\epsilon$) by the positive $J_*$ term from $I_*=[18.25,18.5]$. Only after all first-order errors are absorbed do we compare $|d_\ell|^2\le C\epsilon^2 s^{0.028}b^{-1}e^{-3.96b}$ against the \emph{second-order} ($\propto\epsilon^2$) elastic lower bound $\epsilon^2 h^{-2}b^{-1/2}e^{-2.2b}$ from $I=[4.25,4.5]$; since $(3.96-2.2)/50=0.0352>0.028$, we obtain $|d_\ell|^2=o(\Im d_\ell)$ uniformly with a threshold independent of both $B$ and $\epsilon$. The first-order bound alone decays too fast to dominate this estimate of the square.

\subsection{Diffraction region, soft edge, and exterior saddles}\label{sec:diffraction}

We now cover the entire continuum $0\le b\le h/50$ uniformly (SM~Sec.~7). For a multiplier $M$ equal either to $1$ or to the signature factor $\mathcal{S}(p)=i-\cot(\pi p/2)$, define
\begin{align}
\mathcal{P}_M(z) &= \frac{H(z)J_*(z)}{z}\int_{-1}^1 k''(v)e^{h(p(z,v)-1)}M(p(z,v))\,dv, \nonumber\\
\mathcal{U}_M(z) &= \int_{-1}^1 Q(z,v)e^{h(p(z,v)-1)}M(p(z,v))\,dv, \nonumber\\
\mathcal{I}[W] &= \int_{\mathbb{R}^2} e^{ib\xi_1} W(-|\xi|^2)\,d^2\xi.
\label{eq:diffraction_defs}
\end{align}
Combining the two equal negative-transfer orientations in Eq.~\eqref{eq:amplitude}, truncating $t=-q_0^2$ at $q_0=s^{1/20}$, replacing $u=-s+4+q_0^2$ by $-s$ in the dispersion kernel, evaluating the pure-power dispersion integral $i+\frac{2}{\pi}\PV\int_0^\infty x^{p-1}(x^2-1)^{-1}\,dx=\mathcal{S}(p)$, and approximating Laplace's Legendre integral by $e^{ibq_0\cos\phi}$ reduces the background-subtracted partial wave with an absolute error (SM~Eq.~(26)):
\begin{align}
d_\ell &= \frac{1}{\pi\beta(s)}\mathcal{I}[\epsilon\mathcal{P}_{\mathcal{S}}+\mathcal{U}_{\mathcal{S}}] + O(\epsilon s^{-0.4}), \nonumber\\
\Im d_\ell &= \frac{1}{\pi\beta(s)}\mathcal{I}[\epsilon\mathcal{P}_1+\mathcal{U}_1] + O(\epsilon s^{-0.4}).
\label{eq:absolute_reduction}
\end{align}

To achieve relative bounds near and outside the disk edge, shift the contour upward via $\xi\mapsto\xi+i\mathbf{r}$ ($\mathbf{r}=re_1$, $0\le r\le 5$), writing $z=(\mathbf{r}-i\xi)^2$ for the bilinear square and $\mathcal{I}_r$ for the shifted plane integral (including $e^{-br}$). Crossing a transfer cut beginning at $y_0$ adds a vertical slit integral (SM~Eq.~(27))
\begin{equation}
2\int_{\mathbb{R}} d\xi_2 \int_{\sqrt{y_0+\xi_2^2}}^r e^{-b\kappa}\Abs W(\kappa^2-\xi_2^2)\,d\kappa.
\label{eq:slit_int}
\end{equation}
For $M=1$, Proposition~\ref{prop:sector} ensures that the slit integral for $\epsilon\mathcal{P}_1+\mathcal{U}_1$ is nonnegative up to $O(Ns^{-1/2})$, and at $r=5$ satisfies (SM~Eq.~(28))
\begin{equation}
\text{slit}|_{r=5} \ge \frac{c}{h^3}\bigl[\epsilon^2 e^{-2.2b} + \epsilon e^{h g_*(\nu)}\bigr] - CNs^{-1/2},
\label{eq:slit_r5}
\end{equation}
where $g_*(\nu)=\min_{y\in I_*}\{f(\sqrt{y})-\nu\sqrt{y}\}$.

On the shifted plane, introduce the velocity-dependent phase $\phi_\eta(\mathbf{r})=d(\mathbf{r}^2)+c(\mathbf{r}^2)\mathbf{r}\cdot\eta$ ($|\eta|\le 1$). Its Hessian on $|\mathbf{r}|\le 5$ is uniformly positive definite for small $c_0$, and the Stieltjes representation of $L$ supplies a uniform real-part decrement $c_1>0$ (SM~Eq.~(29)):
\begin{align}
\Re\phi_\eta(\mathbf{r}-i\xi) &\le \phi_\eta(\mathbf{r}) - c_1\min(|\xi|^2,1), \nonumber\\
\Re[d(z)+vc(z)\sqrt{z}] &\le d(r^2)+|v|rc(r^2) - c_1\min(|\xi|^2,1).
\label{eq:re_decrement}
\end{align}
From Eq.~\eqref{eq:re_decrement}, the linear endpoint vanishing of $Q(z,v)$, and its order-three zero $z^3$, the lifted correction satisfies for either multiplier $M\in\{1,\mathcal{S}\}$ (SM~Eq.~(30))
\begin{equation}
|\mathcal{I}_r[\mathcal{U}_M]| \le CN e^{hf(r)-br}\frac{(r^2+h^{-1})^3}{h(1+hr)^2}.
\label{eq:U_shift_bound}
\end{equation}
For the seed $\mathcal{P}_M$, rotational invariance lifts the marginal $k(v)$ to the two-dimensional disk weight $w(\eta)=C_w(1-|\eta|^2)^{5/2}$ via $\int_{-1}^1 k(v)e^{v\sqrt{z}\,u}\,dv=\int_{|\eta|\le 1} w(\eta)e^{u\mathbf{q}\cdot\eta}\,d^2\eta$ ($z=\mathbf{q}^2$), giving (SM~Eq.~(31))
\begin{align}
\mathcal{P}_M(z) &= H(z)J_*(z)c(z)^2\int_{|\eta|\le 1} w(\eta)e^{h\phi_\eta(\mathbf{q})} \nonumber\\
&\quad\times\bigl[h^2 M + 2h M' + M''\bigr]\bigl(1+\phi_\eta(\mathbf{q})\bigr)\,d^2\eta,
\label{eq:P_disk}
\end{align}
with the common-shift bound $|\mathcal{I}_r[\mathcal{P}_M]|\le Ch e^{hf(r)-br}$ (SM~Eq.~(32)).

Three distinct asymptotic mechanisms now control $0\le\nu\le 1/50$ continuously through the soft edge:

\emph{1. Soft edge ($0\le\nu\le f'(1)$; SM~Sec.~7.3).}---Assigning a \emph{separate} real saddle $\mathbf{r}_\eta$ to each disk velocity $\eta$ via $\nabla\phi_\eta(\mathbf{r}_\eta)=\nu e_1$ produces a unique saddle with $|\mathbf{r}_\eta|<3/2$, below the first cut. Setting $I_\eta=\nu\mathbf{r}_\eta\cdot e_1-\phi_\eta(\mathbf{r}_\eta)\asymp|\nu e_1-c_0\eta|^2$ and defining the master profile
\begin{equation}
\mathcal{L} = h\int_{|\eta|\le 1} w(\eta) e^{-hI_\eta}\,d^2\eta,
\label{eq:master_L}
\end{equation}
shifting each $\eta$-integral to $\mathbf{r}_\eta$ and scaling $\xi=\zeta/\sqrt{h}$ gives (SM~Eq.~(33))
\begin{equation}
c\mathcal{L} \le \mathcal{I}[\mathcal{P}_1] \le C\mathcal{L}, \qquad
|\mathcal{I}[\mathcal{P}_{\mathcal{S}}]| \le C\mathcal{L}, \qquad \mathcal{L}\le C.
\label{eq:L_equiv}
\end{equation}
To compare the lifted correction~\eqref{eq:U_shift_bound} against $\mathcal{L}$, set $r=0,I=0$ when $\nu\le c_0$, and let $r\in(0,1]$ solve $f'(r)=\nu$ with $I=r\nu-f(r)$ when $c_0<\nu\le f'(1)$. Restricting $\eta$ to a small region of size $h^{-1/2}$ near $\nu e_1/c_0$ (for $\nu\le c_0$) or to $1-\eta_1\in[\Delta,2\Delta]$, $|\eta_2|\le ch^{-1/2}$ with $\Delta=h^{-1/2}/(1+\sqrt{h}\,r)$ (for $\nu>c_0$) yields the sharp edge lower bound (SM~Eq.~(34))
\begin{equation}
\mathcal{L} \ge c h^{-5/4}(1+\sqrt{h}\,r)^{-7/2} e^{-hI}.
\label{eq:edge_lb}
\end{equation}
Now compare Eq.~\eqref{eq:U_shift_bound} at this $r$ against Eq.~\eqref{eq:edge_lb}: for $r\le h^{-1/2}$ (including right on the soft boundary $\nu=c_0$), the $z^3$ zero reduces Eq.~\eqref{eq:U_shift_bound} to $CN h^{-4}e^{-hI}$ against $ch^{-5/4}e^{-hI}$, while for $h^{-1/2}\le r\le 1$, Eq.~\eqref{eq:U_shift_bound} has polynomial factor $h^{-3}r^4$ against the lower factor $h^{-3}r^{-7/2}$ (with $r^4\le r^{-7/2}$). Thus $|\mathcal{I}_r[\mathcal{U}_M]|\le CN\mathcal{L}$ uniformly through $\nu=c_0$. Since $I\le 1/50$, the absolute error $O(\epsilon s^{-0.4})$ in Eq.~\eqref{eq:absolute_reduction} is $o(\epsilon\mathcal{L})$. Taking $N/\epsilon$ sufficiently small yields $\Im d_\ell\ge c\epsilon\mathcal{L}$ and $|d_\ell|\le C\epsilon\mathcal{L}$, so $|d_\ell|^2/\Im d_\ell=O(\epsilon)$ uniformly across the entire disk and edge.

\emph{2. Exterior saddles ($f'(1)\le\nu\le f'(5)$; SM~Sec.~7.4).}---Choose $r\in[1,5]$ solving $f'(r)=\nu$. Near $\xi=0$, using $k''(1-u)=48C_k u+O(u^2)$ inside $\mathcal{P}_1$ isolates an endpoint saddle along $v\to 1$. Even as the shifted plane passes directly across the branch point $z=18$ of $J_*$, the two half-planes $\xi_1>0$ and $\xi_1<0$ approach opposite banks of $J_*$ with uniform $O(|\xi|^{1/2})$ errors and equal half-Gaussian integrals, producing a strictly positive leading coefficient proportional to $\Re J_*(r^2+i0)>0$ (SM~Eq.~(35)). Adding the nonnegative slit contribution and dominating Eq.~\eqref{eq:U_shift_bound} ($O(Nh^{-3}e^{hf(r)-br})$) gives (SM~Eq.~(36))
\begin{equation}
\Im d_\ell \ge c\epsilon h^{-3} e^{hf(r)-br}.
\label{eq:ext_Im}
\end{equation}
To bound the complex wave $|d_\ell|$ without requiring any sign for $\mathcal{S}(p)$ across cuts, shift only to the subthreshold radius $\tau=\min(r/2,1.85)<2$, below the first transfer cut at $4$. Equations~\eqref{eq:U_shift_bound} and~\eqref{eq:P_disk} yield $|d_\ell|\le C\epsilon h e^{hf(\tau)-b\tau}+C\epsilon s^{-0.4}$. Strict convexity of $f$ for $r\le 3.7$ and the explicit $c_0=0$ margins $f(5)>0.00016$, $f(1.85)<0.000022$, $0.000066<f'(5)<0.000068$ yield the uniform exponent gap (SM~Eq.~(37))
\begin{equation}
f(r)-rf'(r) - 2\bigl[f(\tau)-\tau f'(r)\bigr] > 0 \qquad (1\le r\le 5),
\label{eq:ext_gap}
\end{equation}
which persists for all sufficiently small $c_0>0$ and implies $|d_\ell|^2=o(\Im d_\ell)$ uniformly.

\emph{3. Intermediate tail ($f'(5)\le\nu\le 1/50$; SM~Sec.~7.5).}---Fix the shift at $r=5$ in $\Im d_\ell$. Strict convexity of $f$ implies $g_*(\nu)\ge f(5)-5\nu+\delta_*$ for a constant $\delta_*>0$ (the minimum occurs at $\nu=f'(5)$, where the tangent lies strictly below $f$ on $\sqrt{I_*}$). Therefore, just as in the far tail, the \emph{first-order} $J_*$ slit term $\epsilon h^{-3}e^{h g_*(\nu)}$ in Eq.~\eqref{eq:slit_r5} absorbs both the plane bounds (SM~Eqs.~(30), (32)) and the $O(\epsilon s^{-0.4})$ reduction error, giving (SM~Eq.~(38))
\begin{equation}
\Im d_\ell \ge c h^{-3}\bigl[\epsilon^2 e^{-2.2b} + \epsilon e^{h g_*(\nu)}\bigr].
\label{eq:inter_tail}
\end{equation}
Bounding $|d_\ell|$ with the subthreshold shift $1.85$ and using $2f(1.85)<(3.7-2.2)f'(5)$ (from the same explicit margins) ensures that $|d_\ell|^2$ is $o(\epsilon^2 h^{-3}e^{-2.2b})$ uniformly at \emph{second order}.

Combining Secs.~\ref{sec:compact_far} and~\ref{sec:diffraction} yields our third structural proposition.

\begin{proposition}[Uniform large-energy unitarity; SM~Secs.~6.2, 7]\label{prop:large_energy}
For fixed sufficiently small $c_0>0$, there exist constants $\eta_*>0$, $\epsilon_0>0$, and a finite threshold $S_*\ge S_0$---all independent of the final background strength $B$---such that whenever $B\ge B_0$, $N/\epsilon\le\eta_*$, and $\epsilon\in(0,\epsilon_0)$, the background-subtracted partial waves satisfy
\begin{equation}
2|d_\ell(s)|^2 \le \Im d_\ell(s) \qquad (s\ge S_*,\ \text{all even }\ell\ge 0).
\label{eq:d_unitarity}
\end{equation}
\end{proposition}

\section{Scale Hierarchy, Order of Limits, and the Observable}\label{sec:limits}

The estimates now permit all parameters to be fixed before the energy limit (SM Sec.~8).

\begin{enumerate}
\item \emph{Fix $c_0>0$.} Every upper restriction on $c_0$ (trajectory bound $|p-1|<0.011$, uniform convexity and real-part decrement~\eqref{eq:re_decrement}, interior saddle bound $|\mathbf{r}_\eta|<3/2$, and persistence of the strict gaps~\eqref{eq:ext_gap} and $2f(1.85)<1.5f'(5)$) holds at $c_0=0$ by continuity or independently of any lower bound on $c_0$. Fix one such $c_0>0$; subsequent constants may depend on $c_0$.
\item \emph{Fix $B_0$, $\eta_*$, $\epsilon_0$, and $S_*$ (independent of final $B$).} Choose $B_0\ge 1$ and $\eta_*>0$ for Proposition~\ref{prop:sector} and Proposition~\ref{prop:large_energy}, which fixes the finite large-energy threshold $S_*\ge S_0$ and $\epsilon_0>0$ so that Eq.~\eqref{eq:d_unitarity} holds for all $s\ge S_*$ and all even $\ell\ge 0$ whenever $B\ge B_0$, $N/\epsilon\le\eta_*$, and $\epsilon\le\epsilon_0$. Crucially, because all first-order errors at and beyond $\nu=f'(5)$ were absorbed by first-order positive terms before the second-order comparison of $|d_\ell|^2$, $S_*$ has no dependence on the final $B$ or $\epsilon$.
\item \emph{Fix the final background strength $B\ge B_0$.} With $S_*$ now frozen, increase $B\ge B_0$ once so that the second inequality of Eq.~\eqref{eq:compact_bounds} leaves
\begin{equation}
\Im a_\ell(s) = \Im d_\ell(s) + \epsilon B\,b_\ell(s) \ge \tfrac{1}{2}\epsilon B\,b_\ell(s)
\label{eq:compact_Im}
\end{equation}
for all $s\in[17,S_*]$ and all even $\ell\ge 0$.
\item \emph{Fix $\epsilon>0$.} Holding $c_0$, $S_*$, and $B$ fixed, choose $\epsilon\in(0,\epsilon_0)$ small enough that:
\begin{itemize}
\item Proposition~\ref{prop:closure} applies and Eq.~\eqref{eq:fp_norm} enforces $N/\epsilon\le C_1\epsilon(1+B)^2\le\eta_*$ (and $N\le\epsilon$);
\item on $[17,S_*]$, the first inequality of Eq.~\eqref{eq:compact_bounds} gives $|a_\ell|^2\le C_{S_*}m^2 b_\ell/g\le\frac{1}{2}\epsilon B b_\ell\le\Im a_\ell$ since $g$ is bounded away from zero there;
\item on $(16,17]$, because $1-\lambda(s)$ vanishes at least linearly at $16$ while $g(s)=8\sqrt{s-16}/s$, the ratio $(1-\lambda)/g$ is bounded, so Eq.~\eqref{eq:compact_bounds} gives $(1-\lambda)|a_\ell|^2<\epsilon B b_\ell$ simultaneously for all even spins, which by Eq.~\eqref{eq:elastic_identity} implies strict inelastic slack $|a_\ell|^2<\Im a_\ell$ immediately above $16$;
\item on $s\ge S_*$, Eq.~\eqref{eq:e_bound} yields $2\epsilon^2 B^2|e_\ell|^2\le\epsilon B b_\ell$. Combining this with Eq.~\eqref{eq:d_unitarity} gives
\begin{align}
|a_\ell(s)|^2 &\le 2|d_\ell(s)|^2 + 2\epsilon^2 B^2|e_\ell(s)|^2 \nonumber\\
&\le \Im d_\ell(s) + \epsilon B\,b_\ell(s) = \Im a_\ell(s).
\label{eq:high_s_unitarity}
\end{align}
\end{itemize}
\end{enumerate}
Since $|a_\ell|^2\le\Im a_\ell$ automatically implies $\Im a_\ell\le 1$, and Eq.~\eqref{eq:elastic_identity} gives exact equality on $(4,16]$, all unitarity requirements in Theorem~\ref{thm:main}(ii) hold for this single fixed amplitude $A\in\mathcal{A}$.

We now take $s\to\infty$ at fixed $(c_0,B,\epsilon)$ to compute the forward absorptive part and cross section (SM~Sec.~8). Evaluating Eq.~\eqref{eq:amplitude} at $t=0$ ($u=4-s$) for $s\ge 21$:
\begin{itemize}
\item $U(0,s)=0$ identically by the $z^3$ factor in Eq.~\eqref{eq:Q_lift}, while two integrations by parts in Eq.~\eqref{eq:PUVF} yield $P(0,s)=c_0^2 s\log^2 s$ since $\int_{-1}^1 k(v)\,dv=1$ and $H(0)=J_*(0)=1$;
\item the slow remainder satisfies $V(0,s)=O(Ns^{1/2})$, the crossed transfer $u=4-s$ decays rapidly by $H(4-s)$, the orientation with transfer $s$ decays by Eq.~\eqref{eq:disp_bounds} (its slow density has no jump for $s>17$), and the background absorptive part is $O(\epsilon B s^{-1/2})$.
\end{itemize}
Consequently,
\begin{equation}
\Im A(s+i0,0) = \epsilon c_0^2 s\log^2 s + O_B(s^{1/2}),
\label{eq:forward_ImA}
\end{equation}
and the optical theorem~\eqref{eq:sigma_def} gives $\sigma(s)/\log^2 s\to 8\pi\epsilon c_0^2$. Finally, on $u\in[1,2]$ the ratio $\log^2(Su)/\log^2 S$ tends uniformly to $1$ as $S\to\infty$ and $2\int_1^2 u^{-2}\,du=1$, establishing Eq.~\eqref{eq:main_limit}:
\begin{equation}
\lim_{S\to\infty} R_A(S) = \lim_{s\to\infty}\frac{\sigma(s)}{\log^2 s} = 8\pi\epsilon c_0^2 > 0.
\label{eq:RA_limit}
\end{equation}

\section{Soft-Disk Partial-Wave Profile and Phase-Space Counting}\label{sec:profile}

The mechanism behind sustained $\log^2 s$ growth is transparent directly in partial-wave space (SM~Sec.~9). Extending $w(\eta)=C_w(1-|\eta|^2)^{5/2}$ ($C_w=7/(2\pi)$) by zero off the unit disk, rescaling $\xi=\zeta/h$ in Eq.~\eqref{eq:absolute_reduction} gives the integrand of $\mathcal{P}_{\mathcal{S}}$ on $|\xi|\le 1$ (after two integrations by parts in $v$ and dividing by $h^2$) as $H J_* c^2 e^{hd}$ times the $v$-integral of
\begin{equation}
k(v)e^{ivc(-|\xi|^2)|\zeta|}\bigl[\mathcal{S}(p) + 2\mathcal{S}'(p)/h + \mathcal{S}''(p)/h^2\bigr].
\label{eq:rescaled_integrand}
\end{equation}
Because $k,k',k''$ vanish at $v=\pm 1$ and $c(-|\xi|^2)$ has a positive minimum on $|\xi|\le 1$, four additional integrations by parts in $v$ bound the $v$ integral of Eq.~\eqref{eq:rescaled_integrand} uniformly by $C(1+|\zeta|)^{-4}$, while $|\xi|>1$ is exponentially small in $h$ by Eq.~\eqref{eq:re_decrement}. By dominated convergence, the rescaled integrand converges in $L^1(\mathbb{R}^2)$ to $i c_0^2$ times the two-dimensional Fourier transform of $w$ evaluated at $c_0\zeta$ (since $\mathcal{S}(1)=i$). Fourier inversion with the prefactor $1/(\pi\beta(s))$ in Eq.~\eqref{eq:absolute_reduction} yields $4\pi i\epsilon w(\nu e_1/c_0)=14i\epsilon[1-(\nu/c_0)^2]_+^{5/2}$. Meanwhile, the lifted correction costs $O(Nh^{-4})$ by Eq.~\eqref{eq:U_shift_bound} at $r=0$, the background vanishes as $g(s)\to 0$ by Eq.~\eqref{eq:e_bound}, and the far tail $b\ge h/50$ vanishes exponentially by Eq.~\eqref{eq:far_tail} (with $c_0<1/50$). This proves Eq.~\eqref{eq:main_profile} uniformly over all even $\ell\ge 0$ (SM~Eq.~(39)).

\begin{figure}[t]
\includegraphics[width=\columnwidth]{profile.pdf}
\caption{\label{fig:profile}Limiting absorption from Eq.~\eqref{eq:main_profile}. The scaled disk has a soft edge at $\nu=c_0$ (dashed line). At finite energy the exterior waves obey the relative bounds in Table~\ref{tab:regimes}.}
\end{figure}

Figure~\ref{fig:profile} shows the limiting profile. Physically, the effective interaction radius grows linearly with $\log s$ because the continuum of moving powers $p(z,v)$ coalesces at $z=0$; at negative momentum transfer $t=-|\xi|^2$, the resulting phases are projections of velocities $\eta$ distributed over a two-dimensional disk with soft density $w(\eta)$. Unlike a sharp black disk, the interior carries small finite opacity of order $\epsilon$ and the boundary at $\nu=c_0$ is soft.

As an independent normalization cross-check, summing even spins ($\Delta\ell=2$, hence $\Delta\nu=4/(\sqrt{s-4}\log s)$) converts the partial-wave weight $(2\ell+1)/[(s-4)h^2]$ into $\frac{1}{4}\nu\,d\nu$ in the continuum limit. Substituting Eq.~\eqref{eq:main_profile} into the sum restricted to $\nu\le c_0$ in Eq.~\eqref{eq:sigma_def} reproduces the exact forward coefficient of Eq.~\eqref{eq:RA_limit}:
\begin{equation}
4\pi\int_0^{c_0} 14\epsilon\,\bigl[1-(\nu/c_0)^2\bigr]^{5/2}\nu\,d\nu = 8\pi\epsilon c_0^2.
\label{eq:opt_check}
\end{equation}
This equals the full coefficient, so the nonnegative exterior contribution is $o(\log^2 s)$.

\section{Discussion}\label{sec:discussion}
Exact elastic unitarity permits sustained $\log^2s$ growth in the two-to-two amplitude class $\mathcal A$. At fixed cut label the correction follows the transfer-dependent exponent, while the forward zero protects the seed. The two spectral scales play distinct roles: the first-order cut at 18 absorbs signed crossed terms and the elastic cut near 4 controls the squared wave. The resulting disk has small opacity; determining the largest coefficient allowed by these amplitude conditions remains open.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820351/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820351}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}